\documentclass[aps,prl,10pt,floatfix,twocolumn,superscriptaddress,longbibliography]{revtex4-2}

\usepackage{lmodern}\usepackage{graphicx,booktabs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hypertexnames=false]{hyperref}

\definecolor{apsblue}{RGB}{24,58,108}

\hypersetup{
  colorlinks=true,
  linkcolor=apsblue,
  citecolor=apsblue,
  urlcolor=apsblue,
  pdftitle={Diffusion, DC Conductivity, and Mobility Edges in the Three-Dimensional Anderson Model},
  pdfauthor={Jiaxu Wen}
}

\usepackage{adjustbox}
\newcommand{\mathscr}[1]{\mathcal{#1}}

\newcommand{\fitmath}[2]{\adjustbox{max width=\dimexpr\linewidth-#1pt\relax}{$\displaystyle #2$}}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother

\title{Diffusion, DC Conductivity, and Mobility Edges\texorpdfstring{\\}{ }in the Three-Dimensional Anderson Model}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Version 3.8.0, 2 January 2027}

\begin{abstract}
At fixed weak disorder, which energies of the three-dimensional Anderson model support diffusion, and how does their electrical conductivity appear in a static measurement? For independent site energies uniform on $[-\lambda,\lambda]$, set $r_0=6+0.08424367\ldots\,\lambda^2$ and $\ell=1+\log(1/\lambda)$. For each fixed $\epsilon>0$ and sufficiently small $\lambda$, the density of states, diffusivity and sharp zero-temperature dc conductivity are positive, finite and continuous at every energy with $|E|<r_0-\epsilon\lambda^4\ell^{192}$. A wave packet with energy width decreasing more slowly than inverse time approaches a single Gaussian after sample normalization and diffusive rescaling. Its diffusivity satisfies the Einstein relation. The same conductivity fixes the logarithmic coefficient of a truncated Fermi-projection moment and of the connected static structure factor. Strong dynamical localization holds within the spectrum for $|E|\ge r_0+\lambda^4\log(1/\lambda)/(72\pi^2)+C\lambda^4$. Together the two bounds confine the phase boundaries and imply reentrance just outside the free band. The interior analysis uses specified finite-matrix estimates of the weak-disorder spectral construction.
\end{abstract}

\maketitle
\setcounter{secnumdepth}{2}

\section{Introduction, Model, and Main Results}

On $\ell^2(\mathbb{Z}^3)$, consider the discrete Anderson operator
\[
\begin{gathered}
(H_\lambda f)(x) = -\sum_{|y-x|_1 = 1} f(y) + \lambda \omega_x f(x),\\
\omega_x \stackrel{\mathrm{iid}}{\sim} \mathrm{Unif}[-1,1],
\end{gathered}
\]
with almost-sure spectrum $\Sigma_\lambda = [-6-\lambda, 6+\lambda]$. At fixed $\lambda > 0$, let $\mathrm{SI}$ denote the set of energies admitting a neighborhood on which strong Hilbert--Schmidt dynamical localization holds for every compact subinterval $I$, finite set $B$, and $p > 0$:
\[
\mathbb{E}\sup_{t\in\mathbb{R}}\|(1+|X|_\infty)^{p/2} e^{-itH_\lambda} 1_I(H_\lambda) 1_B\|_{\mathrm{HS}}^2 < \infty.
\]
Let $\mathrm{MT} = \Sigma_\lambda \setminus \mathrm{SI}$ and let $S^{\mathrm{ac}}_\lambda$ denote the closed support of the absolutely continuous spectrum. Throughout this paper, the disorder strength $\lambda > 0$ is fixed before taking infinite volume, and infinite volume is taken before sending the frequency width $h \downarrow 0$ or the time $T \to \infty$; only afterwards is the small-disorder limit $\lambda \downarrow 0$ considered.

Recent progress~\cite{OAI26} established purely absolutely continuous spectrum on a fixed disorder-independent subinterval strictly inside the clean band $[-6,6]$ for $d \ge 3$. On a fixed interior window, Ref.~\cite{Transport} derived the sharp dc limit almost everywhere and the Einstein relation. Version~2~\cite{WenOverview} added the filtered heat-kernel mixture and established a moving-window enclosure with an inner error of order $\lambda^3\ell^{100}$ and an outer error of order $\lambda^4\ell^2$, and derived reentrance. The present work addresses three refinements: (i)~tightening both sides of the mobility-edge enclosure and resolving the scale of the weak crossings; (ii)~removing the almost-everywhere energy restriction to obtain continuous, positive, finite $n(E)$, $D(E)$, and $\sigma(E)=n(E)D(E)$ together with a single-Gaussian real-time wavepacket law at \emph{every} specified energy $E$; and (iii)~extracting the exact dc conductivity $\sigma(E)$ directly from equal-time static Fermi-projection correlations.

\begin{table*}[t]
\caption{Which limit answers which question? In the transport rows the infinite-volume limit comes first at fixed weak disorder.}
\begin{tabular}{p{.24\textwidth}p{.26\textwidth}p{.415\textwidth}}
\toprule
Question & Measurement & Result and location \\
\midrule
Where is the boundary? & Vary $E$ at fixed $\lambda$ & Both boundary sets lie between the radii in (O1). \\
Can the metal reappear? & Vary $\lambda$ at $|E|=6+h$ & Two or more crossings; (O3) locates all weak ones. \\
Is there a dc coefficient? & Shrink the frequency window & Both readings give $\sigma=nD$ at every interior energy, (Pt1). \\
What is the packet shape? & Compare widths $\delta_T$ and $1/T$ & A mixture for fixed width, a single Gaussian for $1/T\ll\delta_T\ll1$, and the resolution law (Zp2) at $1/T$. \\
Can a static probe recover it? & Truncate the Fermi projection & The two logarithmic coefficients in (Zp4) determine $\sigma$. \\
\bottomrule
\end{tabular}
\end{table*}
The center of the enclosure is fixed by the free lattice integral:
\[
\begin{gathered}
r_0 = 6 + c_0\lambda^2,\qquad
 c_0 = \frac{g_0}{3}\\
= \frac{1}{3}\int_{[-\pi,\pi]^3}\frac{d^3k}{(2\pi)^3(6 - 2\sum_{j=1}^3\cos k_j)} \simeq 0.08424367,
\end{gathered}
\]
Here $I_\lambda=(-r_-,r_-)$ with radii defined in (O1). We take infinite volume before the time or frequency limit. The interval between the two radii may contain more than one boundary. The logarithmic coefficient in $r_+$ belongs to the exterior bound.

Which experiment detects a mobility edge? In transfer-matrix studies of reentrance~\cite{BSK87,dQ01}, de Queiroz varied the disorder at fixed energy outside the free band; the full box width in Ref.~\cite{dQ01} is $2\lambda$ here. For every sufficiently small excess $h>0$ we prove at least two transitions on $|E|=6+h$ in infinite volume. Varying energy and disorder together can give at least three. For the dynamics we instead fix the disorder, in contrast with joint scaling limits~\cite{ESY08,FuWang}. Goel~\cite{Goe26a,Goe26b} gives a joint-limit heat law and fixed-disorder bounds. For random signs, Hokanson~\cite{Hok} obtains a heat mixture at fixed disorder. Henriksson~\cite{Hen26} treats spectral windows and positive-temperature regular response. Here the disorder remains fixed while the bandwidth and frequency shrink, and the window extends beyond the free band. At positive disorder a prescribed energy can be exceptional for a statement proved by energy integration. The two steps that remove this exception are the joint comparison of local resolvents at different heights and a summable bound on the drop of the current kernel.

Figure~\ref{fig:edge} separates two ways of approaching the weak-disorder boundary.
\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{assets/Enclosure.pdf}
\caption{\label{fig:edge}Two cuts through the enclosure (schematic). (a) Energy ordering in (O1) for sufficiently small $\lambda$, with the unresolved interval enlarged. The dotted fill ends at the spectral edge. (b) Inside the spectrum, the leading shift $c_0\lambda^2$ puts the weak crossing at $\lambda\sim\sqrt{h/c_0}$ for $|E|=6+h$. The open circle marks this leading estimate. The uncertainty bounded in (O3) is suppressed; the number of crossings inside that window is not fixed. The large-disorder transition lies outside the plot.}
\end{figure*}
\paragraph{Proof inputs.} The interior argument uses the finite-matrix estimates and Proposition~9.2 of Ref.~\cite{OAI26}. The Supplement contains the construction (Q, X), exterior localization (U, S), current estimates (Ht, C), rare states (N), and the topology of the joint boundary (T). For periodic cubes, the conditional GOE comparison at each fixed energy in the interior window of Ref.~\cite{WenLevels}, using its continuous density of states, now appears there with a single-sample limit. It probes spacings of order $L^{-3}$ rather than the diffusion scale $L^{-2}$.
\paragraph{Observables.}
Sections SP1--SP3 of the Supplement give the finite-volume criteria D1--D11, the current comparison R and the heat argument D, respectively. The continuity argument C1--C9 starts on the fixed window; Ht1--Ht5 specify its moving-window inputs. We take $v_j=i[H,X_j]$ and $\Phi(da,db)$ to be its joint left/right spectral measure in the trace per site. For $w=a-b$, the even zero-temperature measure and the two readings in Pt1 are
\[
\begin{gathered}
\Sigma_E^0(B)=\pi\int_{(a-E)(b-E)<0}\frac{1_B(w)}{|w|}\,d\Phi(a,b),\\
 C_E(h)=\frac{\Sigma_E^0([-h,h])}{2h},\qquad
 A_E(h)=\frac1\pi\int\frac{h\,\Sigma_E^0(dw)}{h^2+w^2}.
\end{gathered}
\]
See Th1 and DC1 in Secs.~SP4--SP5 of the Supplement for the thermal limit and conventions.

\section{Quartic Enclosure, Weak Crossings, and Reentrance Topology}\label{sec:p2-enclosure}

\subsection{O1. Sharp scope of the quartic enclosure}

Throughout O let \(c_0=g_0/3>0\) and \(\ell(\lambda)=1+\log(1/\lambda)\) as in Q1. Use the following radii in place of the earlier (F6) radii, with fixed \(\epsilon>0\) and \(\kappa=1/(144\pi^2)\).
\begin{equation}
\begin{gathered}
r_0=6+c_0\lambda^2,\qquad
 r_-=r_0-\epsilon\lambda^4\ell^{192},\\
r_+=r_0+2\kappa\lambda^4\log(1/\lambda)+D\lambda^4 .
\end{gathered}
\tag{O1}
\end{equation}
For every sufficiently small positive half-width, the pure ac, support and MT conclusions below \(r_-\) follow from Q8, C and D9, and SI at and above \(r_+\) inside the spectrum follows from S1--S5, with \(D\) independent of \(\epsilon\). The comparison inequalities are strict on open parameter regions. At \(r_+\) itself SI is relatively open by D6. At \(r_-\) the closure of the pure ac region suffices for membership in the closed support and MT. In statements about the current and spreading in the open region, X1--X4 replace K5, with the excision in K4 enlarged as proved there. They are unnecessary for the spectral conclusion. The physical disorder remains fixed during the large-torus limit. The partial ordering assertions below need only the two spectral inclusions.

On positive energies, let \(S_\lambda\) denote either MT or the closed support of the ac component intersected with the nonnegative half-line. Its central component contains \([0,r_-]\), and \(S_\lambda\subset[0,r_+)\). The latter inclusion uses the pure point consequence of SI. In particular \textbf{every} positive-energy boundary point is in \([r_-,r_+)\), and there is at least one. Let \(\mathcal B_\lambda\) denote either of the two full boundary sets on the original energy line. Reflection gives
\begin{equation}
\begin{gathered}
d_{\rm H}(\mathcal B_\lambda,\{-r_0,r_0\})=o(\lambda^4\ell^{192}),\\
\sup_{E\in\mathcal B_\lambda} (|E|-r_0-2\kappa\lambda^4\log(1/\lambda))_+\le D\lambda^4,\\
|[0,\max S_\lambda]\setminus S_\lambda|=o(\lambda^4\ell^{192}).
\end{gathered}
\tag{O2}
\end{equation}
Vertical positions of the joint MT boundary satisfy the same enclosure. These are uniform bounds on sets. Take the small-disorder upper limit with \(\epsilon\) fixed and then decrease it to zero. In particular all widths are \(o(\lambda^{4-\rho})\) for each fixed \(\rho>0\). There is no bound \(o(\lambda^4)\) here.

\subsection{O2. All weak disorder crossings}

Fix a sufficiently small positive \(\lambda_*\) independently of \(h>0\), with the statements in F4 true on \((0,\lambda_*]\) and (O1) valid there for \(\epsilon=1\). Put \(\lambda_b=\sqrt{h/c_0}\), \(L_h=1+\log(1/h)\). At \(E=\pm(6+h)\) the same SI, ac and high-disorder tail comparisons as in F4 apply. In particular the weak crossings form a nonempty set, and there is another transition above \(\lambda_*\). The weak ones lie in \([\lambda_b/2,2\lambda_b]\). This follows from \(r_+<6+h\) for \(\lambda\le\lambda_b/2\) and \(r_->6+h\) for \(2\lambda_b\le\lambda\le\lambda_*\), using \(\lambda^2\ell^{192}=o(1)\). The first comparison refers to SI only after spectral entry. F5 ensures that entry itself is not a transport transition.

For \textbf{every} weak crossing \(\lambda'\), including any weak crossing of the closed ac support, continuity of the two barriers implies
\[
\fitmath{0}{-(\lambda')^4[2\kappa\log(1/\lambda')+D]
 \le c_0(\lambda')^2-h
 \le\epsilon(\lambda')^4\ell(\lambda')^{192}.}
\]
For each fixed $\epsilon$ the entire crude crossing window eventually lies below its smallness threshold. For the upper deviation, divide by $c_0(\lambda'+\lambda_b)$, use $\lambda'\asymp\lambda_b$, and finally let $\epsilon\downarrow0$. For the lower deviation it suffices to consider $\lambda'\le\lambda_b$. The left inequality first gives $\lambda_b-\lambda'=O(\lambda_b^3 L_h)$. Substitution back into the same inequality replaces $(\lambda')^4/(\lambda'+\lambda_b)$ by $\lambda_b^3/2$ with relative error $O(\lambda_b^2 L_h)$, and the logarithm changes by $O(\lambda_b^2 L_h)$. Thus
\begin{equation}
\begin{gathered}
-\frac{\kappa}{c_0}\lambda_b^3\log(1/\lambda_b)-C_1\lambda_b^3\le\lambda'-\lambda_b,\\
\sup_{\lambda'}(\lambda'-\lambda_b)_+=o(h^{3/2}L_h^{192}).
\end{gathered}
\tag{O3}
\end{equation}
The same argument applies to the projections of joint MT boundary points. This is the version of (F10) used in T. The hierarchy of limits in O1 is essential here. Nothing is inferred about the high-disorder crossing from (O3).

\paragraph{The crossing set.} The two inclusions suffice for reentrance; they do not identify a unique edge. The stronger conclusion in T6 of the supplement is that a single connected subset of the joint MT boundary at positive disorder meets the band-center cut and contains two distinct disorder crossings at each sufficiently small positive excess $h$, on either side of $\lambda_*$. Connectivity here concerns the joint plane, not each fixed-disorder slice.

\subsection{Two consequences of the enclosure}
\paragraph{Three transitions along a straight line.} Take $0<\beta<1/(4c_0)$ and a small slope $a>0$. The line $E=6-\beta a^2+a\lambda$ stays inside the spectrum. At $\lambda=ax$ its excess over $r_0$ is exactly $a^2(x-\beta-c_0x^2)$. Choose three fixed positive values of $x$, one before, one between and one after the two positive roots. The errors in (O1) are $o(a^2)$ there. The three points therefore lie successively in the purely a.c. interior, in SI and again in the purely a.c. interior. Whole-spectrum localization at large disorder supplies the fourth point. This proves at least three changes without assuming a single edge. Supplement T7 locates the two weak crossings up to $o(a^3(1+\log(1/a))^{192})$.

\paragraph{States in the edge layer.} Spectral weight and localization measure different properties. Set $e_\lambda=-r_0$ and $e_c=e_\lambda-2\kappa\lambda^4\log(1/\lambda)$. Let $N_\lambda$ be the integrated density of states per site. For every fixed $J_0>0$, each interval $I$ within $J_0\lambda^4$ of $e_c$ obeys
\[
 c_{J_0}\lambda^2|I|\le\int_I dN_\lambda\le C_{J_0}\lambda^2|I|.
\]
There is no minimum interval length. The mass below the second-order reference satisfies
\[
 N_\lambda(e_\lambda)\sim
 \frac{(2\kappa)^{3/2}}{6\pi^2}\lambda^6\log^{3/2}(1/\lambda).
\]
See N1--N5 of the supplement for the local compression argument, the rare-tail regime and the distinction between these two reference energies.

\section{Pointwise Diffusion, DC Conductivity, and Shrinking-Filter Wavepackets}\label{sec:p2-pointwise}

\subsection{Pt1. Results}

Use Ht1--Ht5, in particular the unchanged open interval \(I_\lambda\). Take infinite volume first at sufficiently small fixed \(\lambda>0\). For each deterministic \(E\in I_\lambda\) let \(R_h=(H-E-ih)^{-1}\). The exceptional sample set in a probability-one assertion may depend on the specified energy.

\begin{enumerate}
\item All \(R_h(i,i)\) have finite upper boundary values almost surely with strictly positive imaginary parts \(Q_i(E)\). Moreover \(Q_i^h(E)=\Im R_h(i,i)\to Q_i(E)\) in \(L^1\). The function \(m(E)=\mathbb E Q_i(E)\) is positive and continuous and \(n(E)=m(E)/\pi\) is a continuous density of states.
\item The functions \(\sigma(E)=b(E)/\pi\) and \(D(E)=b(E)/m(E)\) are positive, finite and continuous. At \textbf{every} such energy the frequency average and adiabatic dc regularization of DC1, using the continuous thermal representative, obey
\begin{equation}
\lim_{h\downarrow0} C_E(h)=\lim_{h\downarrow0} A_E(h)
 =\sigma(E)=n(E)D(E).
\tag{Pt1}
\end{equation}
\end{enumerate}
There is no zero-frequency atom for this representative. For every such energy and every sequence \(h\downarrow0,\ |k|/\sqrt h\to K<\infty\),
\begin{equation}
\begin{gathered}
h\sum_x |R_h(0,x)|^2e^{ik\cdot x}\\
\longrightarrow\ \frac{Q_0(E)}{1+D(E)K^2/2}
 \quad\text{in } L^1(\mathbb P).
\end{gathered}
\tag{Pt2}
\end{equation}
This identifies the energy-resolved diffusion coefficient independently of the definition by a current quotient. The time laws are (Pt8) and (Pt9).

\subsection{Why the current limit is pointwise}
For $p_h(t)=h/(t^2+h^2)$ define
\[
 B(E,h)=\int p_h(a-E)p_h(b-E)\,d\Phi(a,b).
\]
We write $b(E)$ for its limit. A one-sided comparison controls increases as the height falls but does not give a uniform modulus of convergence. For the reverse comparison, remove the long wavelengths of the later minimizer and use the rest as a trial at height $u$. Splitting the inverse evolution at an earlier cut makes the mixed energy linear in the relative error $\epsilon_\lambda$ of (Ht4). Optimizing against the energy of the removed part squares that error. After decorrelation the contraction (C31) reads
\[
\begin{aligned}
 -C_\lambda u^c &\le B(E,u)-B(E,y)\\
 &\le 360\epsilon_\lambda^2[B(E,v)-B(E,y)]+C_\lambda u^c,
\end{aligned}
\]
where $u^{M^2}\le y\le u^M$, $v=u^{1/M^4}$ and $\epsilon_\lambda\to0$. On each compact interior interval, write $a=360\epsilon_\lambda^2<1/20$. For $u_j=\exp(-M^j)$, $v=u_{j-4}$, so the earlier drop spans five steps, including the current one. Absorbing that step gives a contraction over four previous steps. Supplement III, C9 sums it at all heights to obtain
\[
 \sup_E|B(E,h)-b(E)|=O_\lambda((\log(1/h))^{-\beta}).
\]
Here $\beta=\log[(1-a)/(4a)]/(4\log M)$.
Positivity follows from Sec.~Ht5 in the supplement. The next argument treats the random diagonal, for which an averaged current bound is insufficient.

\subsection{Pt2. A power estimate at different resolutions}

Use R, D and Ht2--Ht4. For \(d=100\) and \(u^{d^3}\le y\le u^d\) we first prove that for some \(\gamma>0\)
\begin{equation}
\mathbb P\{|R_y(0,0)-R_u(0,0)|>u^\gamma\}
 \le C_\lambda u^\gamma .
\tag{Pt3}
\end{equation}
Bounds are uniform in the deterministic center on compact subintervals. Both true resolvents use the same disorder field.

Use the torus of Ht2 and the common preparation at variance \(s\). For each height take D \S 4.1's retained set of rows and intersect the two. This includes all common active sites. The expected discarded fraction is at most \(C_\lambda(s^{-P}u^{1/4}+s^{10^{-6}-3.1a_*})\). The first term excludes components touching a newly completed site and the second removes old components failing the residual test with tolerance \(s^{10^{-6}}\). For the true periodic diagonal at either height, D \S 4.2, last display, with Ht4 step 6 gives
\begin{equation}
|R_h^{\rm tor}(i,i)-G_h(i,i)|\le C_\lambda s^{c},\qquad h=u,y
\tag{Pt4}
\end{equation}
on these rows except on a superpolynomially small event. Here \(G_h\) is the prepared inverse before propagation. The single-height propagations use the same true suffixes. The failure bounds are marginal estimates prior to their intersection. This use of D stops before its \S 5 and requires no boundary values for the true diagonal.

On common active indices \(i,j\),
\begin{equation}
|G_y(i,j)-G_u(i,j)|\le C_\lambda s^{.30\delta},\qquad\delta=.01.
\tag{Pt5}
\end{equation}
Start at the common undamped-terminal state. Adding damping on good terminals costs at most \(C_\lambda u^{1/2}s^{-2}\) on active entries by R \S 2.2. R \S 2.3 gives \(C_\lambda s^{.42\delta}\) per group on physical entries after dividing the normalized estimate by \(\sqrt s\). Summing loses at most \(s^{-3\nu}\) up to a negligible tail. Active damping costs \(C_\lambda u/s^2\), and the reset \(C_\lambda s^{.35\delta}\) by the resolvent identity using the two active endpoint row bounds \(O_\lambda(s^{-1/2})\). This proves (Pt5). On active sites \(\Im G_h(i,i)=p_i^h\) is bounded below by a strictly positive number at fixed disorder.

For a retained old component \(U\), write \(U^{+j}\) for its closed lattice \(j\)-neighborhood and \(B=U^{+2}\setminus U\), all active. Put
\[
T=1_{U^{+1}}(H_m-E)1_U,\qquad
 L_h=(T-ih\,1_{U^{+1}}1_U)^\dagger .
\]
These blocks act between the indicated coordinate spaces. The dagger denotes the left inverse by the normal equations. The least singular value of \(T\) is at least \(s^{10^{-6}}\), hence \(\|L_h\|\le2s^{-10^{-6}}\) and
\(\|L_y-L_u\|\le C_\lambda u s^{-4\cdot10^{-6}}\) by subtracting the two normal equations formulas. Let \(J_h=1_{U^{+1}}G_h^{-1}1_B\). Its norm is bounded and \(\|J_y-J_u\|\le C_\lambda(s+u)\) because the real prefixes coincide and the shifts on active sites are \(O_\lambda(s)\). No site outside \(U\cup B\) enters these rows. Writing \(A_h=L_h 1_{U^{+1},*}\), \(C_h=L_hJ_h\), we have
\[
(G_h)_{U,*}=A_h-C_h (G_h)_{B,*}.
\]
First restrict columns to \(B\), then use transpose symmetry to get
\[
(G_h)_{U,U}=(A_h)_{\cdot,U}
   -C_h (A_h)_{\cdot,B}^{\mathsf T}
   +C_h (G_h)_{B,B} C_h^{\mathsf T}.
\]
On \(B\times B\) the difference costs at most \(C_\lambda |B|s^{.30\delta}\). Each separate entry is bounded by \(C_\lambda s^{-1/2}\) using the active row bound. With \(|B|\le C_\lambda s^{-3.1a_*}\), subtracting gives at most
\[
C_\lambda s^{-3.1a_*-8\cdot10^{-6}}
 [s^{.30\delta}+(u+s)s^{-1/2}]=O_\lambda(s^{c'})
\]
for some \(c'>0\). This avoids a bound on the inverse of an isolated terminal restriction.

The expected fraction of true diagonal entries violating the power comparison is thus power-small. The true torus law is translation invariant, regardless of the preparation order. The bound therefore holds at the specified origin. The coupling of R \S 1 with a true Dirichlet cube of radius one third of the torus side applies at both heights with superpolynomial error. This proves (Pt3). The same argument using the positive active diagonal and the active fraction gives constants \(c_\lambda>0,\ p_\lambda>0\) such that
\begin{equation}
\mathbb P\{\Im R_u(0,0)>c_\lambda\}\ge p_\lambda
\tag{Pt6}
\end{equation}
for all small \(u\). Indeed before the extra preparation at least half the torus is active and its expected additional loss tends to zero.

\subsection{Pt3. A boundary value at a deterministic energy}

Take \(u_j=\exp(-d^j)\). By (Pt3) the successive differences along this sequence are absolutely summable outside a null event, by Borel--Cantelli. For the interval \(u_{j+2}\le h\le u_{j+1}\) compare with \(u_j\). In log height take a mesh of spacing at most \(1/j\), with at most \(C j d^{j+2}\) points, including both endpoints. The union bounds are summable, so all mesh errors eventually satisfy the same bound. Between mesh points spectral integration gives
\[
\begin{gathered}
|\partial_{\log h} R_h(0,0)|\le \Im R_h(0,0),\\
|\partial_{\log h}\log\Im R_h(0,0)|\le 1 .
\end{gathered}
\]
The finite mesh limits imply bounded imaginary parts there and thus between mesh points. This proves almost sure convergence as \(h\downarrow0\). By countability it holds at all sites for the specified \(E\).

Convergence is also uniform in probability in the sense of a supremum of probabilities over deterministic energies. Along the sequence the sum of the failure bounds beyond \(j\) is at most \(C_\lambda\sum_{n\ge j}u_n^\gamma\), with tail error on success at most \(\sum_{n\ge j}u_n^\gamma\). For an arbitrary height use (Pt3) once, without a mesh. In particular the limit \(Z(E)\) at site zero is continuous in probability in \(E\), since the fixed-height resolvents are norm continuous. If \(E_n\to E,\ h_n\downarrow0\), then \(R_{h_n}(0,0;E_n)\to Z(E)\) in probability on the same product space.

Positive averaged density alone does not imply pointwise positivity almost surely. For a fixed energy let \(A\) be the event \(\Im Z(E)=0\). Condition on all but one site \(x\). Along the deterministic height sequence, the imaginary part at the origin as a function of the potential value at \(x\) is a real rational function with numerator and denominator of degrees at most two by rank-one inversion. For almost every exterior, convergence to a finite limit holds at Lebesgue-a.e. value of that variable. Normalize each denominator by its maximum coefficient modulus, and divide the numerator by the same factor. The normalized numerators are bounded in coefficient norm because evaluation at three distinct convergence points is bounded and the Vandermonde matrix is invertible. A convergent subsequence of coefficients therefore gives a limiting rational function with nonzero denominator polynomial. Its zero set is null or conull on the interval. Thus the indicator of \(A\) is unchanged a.s. by resampling site \(x\). This holds at every site. Successive independent replacement of any finite set then leaves the event invariant almost surely, making it independent of every cylinder event and hence of itself. By (Pt6) its probability cannot be one. This proves \(Q_0(E)=\Im Z(E)>0\) almost surely.

\subsection{Pt4. Uniform integrability and a continuous density}

For any sequence \(E_n\to E\) in the open interval and \(h_n\downarrow0\), condition on the environment outside the origin. There is a number \(p_n\) depending only on that exterior with
\[
\begin{gathered}
R_{h_n}(0,0;E_n)=(V_0-p_n)^{-1},\\
\Im p_n>0,\qquad V_0=\lambda\omega_0.
\end{gathered}
\]
By Pt3, \(p_n\to p=V_0-1/Z(E)\) in probability, with \(\Im p>0\) a.s. Its limit is exterior measurable up to completion. The conditional expectation of \(Q_0^{h_n}(E_n)\) is the integral of the Poisson kernel centered at \(\Re p_n\), width \(\Im p_n\), against the uniform site law. It is bounded by \(\pi/(2\lambda)\), continuous as a function of the center and positive width, and therefore converges in mean to the analogous integral at \(p\). The latter is the conditional expectation of \(Q_0(E)\) by the inverse identity and independence. We have convergence of the means and convergence in probability of nonnegative variables. Applying dominated convergence to the minimum with the limit along almost surely convergent subsequences proves \(L^1\) convergence. This step controls the rare large diagonal values.

Taking \(E_n=E\) proves the first \(L^1\) assertion. To obtain \(L^1\) continuity of \(Q_0(E)\) choose at each \(E_n\) a height smaller than \(1/n\) making the \(L^1\) error there smaller than \(1/n\), and apply the joint convergence. Compactness gives uniform convergence of \(m_h(E)=\mathbb E Q_0^h(E)\) on compact subintervals. Spectral integration against continuous compactly supported tests makes \(n(E)=m(E)/\pi\) the density of states. Its positivity follows from Pt3. Both bounds on \(Q_0\) in K14 with X give \(m(E)\asymp\sqrt{d_\lambda(E)}\) after the height limit.

\subsection{Pt5. Removing the energy exception in the sharp dc law}

Apply the continuity proof, C1--C9 locally throughout \(I_\lambda\). Its input (C7) is (Ht5) divided by the later variance, and (C10) is exactly (Ht4) divided by that variance. The matching upper bound for the late sweeps follows from (Ht3) with \(p_i^{-2}\le C_\lambda\). The pre-cut and the separate earlier branch in C2 use Ht2 with \(\log N=O_{\xi,M}(j)\) even at the earlier scale. The extra height system in the common preparation uses only individual estimates as specified there. Ht4 gives the signed inverse bounds for the active propagation including C6. The symbol estimate (C9) follows at fixed disorder on the entire momentum torus, by the squared dispersion difference proof in C4. No lower bound uniform in \(\lambda\) on an imaginary coefficient is used in these steps. The coefficient of the earlier drop in (C31) is an absolute constant times the square of the relative error in (Ht4). Thus one choice of small disorder for the enlarged core and both families of shells suffices. The result is locally uniform convergence \(B(E,h)\to b(E)\) and continuity of \(b\).

For precision, take any \(E_n\to E\) in the interval, \(h_n\downarrow0\), and scale \(\Phi\) about \(E_n\) by \(h_n\) in both coordinates, dividing its mass by \(h_n^2\). Call the result \(\mu_n\). For bounded real \(x\) and positive \(y\) bounded above and away from zero,
\(B(E_n+h_nx,h_ny)\to b(E)\) uniformly. This is exactly the first input of R \S 7.1. The second input there follows from (Ht1) at the shifted real center. To state the identification, weight \(\mu_n\) by \(p_i\otimes p_i\), \(p_i(t)=(1+t^2)^{-1}\), and take any weak subsequential limit on the product of one-point compactifications. Form the symmetric pairing of two functions divided by these weights as in R \S 7.1. The diagonal pairing of \(p_z\) is constant \(b(E)\). The self-pairing of \(R_z-R_w\) is zero first for vertically comparable heights, then by holomorphic continuation for all upper \(z,w\). Differentiation gives \([R'_z,R'_w]=0\). Differentiating the constant Poisson diagonal gives \([R'_z,R'_{\bar z}]=0\), which polarizes to all mixed arguments by the power-series proof in R \S 7.1. Thus the pairing of any \(p_z,p_w\) has all mixed derivatives zero, and symmetry and the constant diagonal make it constant. Poisson inversion as there identifies the planar part and exhausts the compactified mass. We obtain
\begin{equation}
\mu_n\ \longrightarrow\ b(E)\,dx\,dy/\pi^2
 \quad\text{vaguely}.
\tag{Pt7}
\end{equation}
The uniform square bound of R (23) follows directly from (Ht1). On the opposite quadrants \(\mu_n\{|x-y|\le r,\ xy<0\}\le C_\lambda r^2\). Thus R \S 7.2's two kernels give the limits \(b(E)/\pi\) for the regular parts of both expressions (Pt1), locally uniformly. The dyadic errors below radius \(\delta\) cost \(O_\lambda(\delta)\) and the adiabatic tail beyond \(M>1\) costs \(O_\lambda(M^{-1})\). No boundedness of a density of \(\Phi\) is assumed.

To fix the pointwise convention, write \(\Gamma_E\) for the off-diagonal integral in R (30). On compact subintervals the square bound gives \(\Gamma_E([-r,r])\le C_\lambda r\) by dyadic summation. Away from this interval the total variation cost of \(E\to E'\) is at most \(C_\lambda |E-E'|/r\), since one endpoint must lie between the two levels and the marginals are bounded by four times the density-of-states measure. Taking \(r=\sqrt{|E-E'|}\) gives local continuity in total variation. The joint diagonal above the open interval vanishes by the square covering of R \S 5. The density of the induced diagonal measure has the identically zero continuous representative here.

By~\cite[Theorem 3(i), (2.55)]{KM08} the positive-temperature measure is the convolution of the zero-temperature measures with the negative Fermi derivative in the level variable. On a compact interior window use the preceding continuity and the zero a.e. atom. The rest is negligible as temperature decreases by the uniform total mass bound from the conductivity sum rule, or by integrating (30) over the levels first and using exponential decay of the derivative off the window. In the latter argument the integrated mass of the crossing term is \(\pi\Phi\{a\ne b\}\le\pi\Phi(\mathbb R^2)\), since each nondegenerate segment has length equal to its denominator. The diagonal term vanishes by (Va5) in the accompanying velocity proof. Thus \(\Gamma_E\) is the full thermal limit in total variation at \textbf{each} such \(E\). This fixes the representative used in (Pt1). An arbitrary null-set modification of a Radon--Nikodym derivative would not have this implication. We have evaluated the sharp integrals directly, without interchanging temperature and frequency limits or asserting that the unbounded position commutator lies in the finite static norm domain.

\subsection{Pt6. The diffusion pole and deterministic times}

Pt4 is precisely the pointwise replacement for [D, (2)] and Ht1--Ht5 give D (1), (4)--(6) and (13)--(21). Here are the remaining applications of the attached proof, including their uniformity.

\begin{itemize}
\item At \(u=y^{1/100}\), D \S 2 uses the two correctors in the common network and the equality of the limits of \(B(E,u)\) and \(B(E,y)\) to obtain (9)--(10). D \S 3 identifies the block energy density with \(a=b(E)/2\). In particular its side \(u^{-24}\) exceeds the independence range \(O(u^{-2})\) for the true truncated resolvent, and the periodized trial functions in D (12) are allowed before the suffixes. The proof uses only the common form estimates and the convergence just established.
\item The \(L^1\) convergence and strict positivity in Pt3--Pt4 allow D \S 5.1's ergodic average and the removal of the discarded tags in (22). This also works if \(E_j\to E\) and \(y_j\downarrow0\). In the true cube use translation invariance and the joint \(L^1\) limit to replace the diagonal by the infinite field at the \textbf{fixed} target \(E\), then take its ergodic average. On the omitted sites truncate the true diagonal at a fixed constant and use uniform integrability and the bound on the omitted fraction. For the gradient use local uniform convergence of \(B\) in D (8)--(12) and centers \(E_j\). The Dirichlet truncation and independence bounds there are uniform in these centers.
\item With these inputs D (23)--(24) replace the two weighted block sums by \(a\) and \(m\) times the same test. The active equation in D \S \S 5.2--5.3 then selects \(\alpha=m/(m+aK^2)\). The physical readout uses simultaneous polarization in D (14), before choosing row signs, followed by the translation-invariant true-row law. The reciprocal-grid error is \(O(y^{-2}/L)\) up to superpolynomial tails as in the last paragraph of D \S 5.3. This proves (Pt2), including along \(E_j\to E\), by Pt4. The conclusion for \(k=0\) is the Ward identity. The proof never evaluates a normalized vector at a prescribed eigenvalue.
\end{itemize}

For \(F\in C_c^\infty(I_\lambda)\), \(U_t=e^{-itH}\), \(\nu_\omega(B)=\langle\delta_0,1_B(H)\delta_0\rangle\), and bounded continuous \(f\) on \(\mathbb R^3\), the fixed-filter limit is
\begin{equation}
\begin{gathered}
\sum_x f(x/\sqrt T)|(U_T F(H))_{x0}|^2\\
\fitmath{29}{\longrightarrow
 \int |F(e)|^2\!\int f\,d\mathcal N(0,2D(e)I_3)\,\nu_\omega(de)
 \quad\text{in }L^1.}
\end{gathered}
\tag{Pt8}
\end{equation}
Here $\mathcal N$ denotes a Gaussian probability law. The fixed-window case appeared in Ref.~\cite{WenOverview}, Theorem~4 (24 December 2026); version~3.0.0~\cite{WenThree} gave (Pt8)--(Pt9) on the moving interior. In a later preprint, Gao~\cite{Gao}, Theorems~1--2, obtains the same mixture on a fixed interval near the lower free edge, allowing finite coherent sums of filtered sites and giving normalized quadratic Wasserstein convergence in probability. Gao's conductivity uses two Lorentzian factors; Pt5 also treats the sharp window. For shrinking filters Gao takes almost every fixed center, while (Pt9) allows $E_T\to E$ at every interior $E$. For the averaged coordinate displacement with a real filter the limit after division by $T$ is $2\int F(e)^2\sigma(e)\,de$ by R, Sec.~8 and Pt5.

\subsection{Pt7. Shrinking the energy filter while taking the time limit}

There is a real-time single Gaussian statement with no fixed energy averaging left in its diffusion coefficient. Let \(E_T\to E\in I_\lambda\), \(\delta_T\downarrow0\), \(T\delta_T\to\infty\). For \(F\in C_c^\infty(\mathbb R)\) set \(F_T(e)=F((e-E_T)/\delta_T)\), \(\psi_T=F_T(H)\delta_0\). Then for every bounded continuous \(f\)
\begin{equation}
\begin{gathered}
\frac1{\delta_T}\sum_x f(x/\sqrt T)|(U_T\psi_T)(x)|^2\\
\longrightarrow\
 \frac{Q_0(E)}{\pi}\|F\|_2^2\int f\,d\mathcal N(0,2D(E)I_3)
 \quad\text{in } L^1 .
\end{gathered}
\tag{Pt9}
\end{equation}
For nonzero \(F\) this gives the Gaussian law for the normalized packet in \(L^1\) as well. Indeed the mass divided by \(\delta_T\) converges in probability to an almost surely strictly positive random variable, and the normalized tests are bounded. Normalization on a zero-mass event can be defined as zero. We prove (Pt9) without assuming a rate of convergence of any coefficients.

\paragraph{One proof for both filter widths.} Write $\delta=\delta_T$. For (Pt8) instead take $\delta=1$, $E_T=0$ and $F_T=F$, with support compactly inside $I_\lambda$. In the fixed case the initial moment is finite by smooth functional calculus, and for small energy differences the covering argument below uses only a compact neighborhood of the support; larger differences cost a bounded constant by finiteness of $\Phi$. For the shrinking case, if \(g\in C_c^\infty\), the initial coordinate moment of \(g((H-E_T)/\delta)\delta_0\) is bounded in expectation uniformly in \(\delta\). Use the commutator formula in DC3 and the squared divided difference of the energy filter. When both arguments are within \(2A\delta\) of the center, with \(\operatorname{supp}g\subset[-A,A]\), \(A\ge1\), the derivative costs at most \(C_g/\delta\), and the current mass is \(O_\lambda(\delta^2)\). Otherwise one argument is inside the smaller window and the other at distance \(r>2A\delta\). The squared divided difference is at most \(C_g/r^2\), bounded by \(C_g p_{E_T+i\delta}(a)p_{E_T+i\delta}(b)\). Thus (Ht1) gives the bound. For the displacement at time \(t\), integrate \(|F_T(b)|^2\min(t^2,4/|a-b|^2)\) against \(\Phi\) as in R \S 8. If \(|a-b|\ge\delta\) and \(b\) is in the filter, the same product majorizes \(c_F/|a-b|^2\). If \(|a-b|\le r\le\delta\) the mass with \(b\) in the filter is at most \(C_\lambda\delta r\) by covering with \(O_F(\delta/r)\) squares of radius \(2r\). Split at \(1/|t|\) and sum dyadic shells above that scale. For \(\delta|t|<1\) use \(t^2\delta^2\le1\). This gives
\begin{equation}
\mathbb E\||X|U_t\psi_T\|^2\le C_{\lambda,F}(1+\delta |t|).
\tag{Pt10}
\end{equation}

Set \(k=q/\sqrt T\), \(W_k=e^{ik\cdot X}\), \(h=p/(2T)\) with \(p>0\). Apply D (34) to the varying filter. In expectation the squared replacement error before taking the scalar product in \(h\,de/\pi\) is bounded by
\[
\begin{gathered}
C_\lambda\int_{\mathbb R}\frac{h\,dr}{h^2+r^2}
 \int_{\mathbb R}|F_T(b+r)-F_T(b)|^2\,db\\
\le C_{\lambda,F}\int_{\mathbb R}\frac{h\,dr}{h^2+r^2}
                  \min(\delta,r^2/\delta)\le C_{\lambda,F}h .
\end{gathered}
\]
The first step uses the bounded mean spectral density. The two vector norms squared in this integrated mean are \(O_\lambda(\delta)\). Thus after division by \(\delta\) the scalar error in \(L^1\) is \(O(\sqrt{h/\delta})=o(1)\). Substituting \(e=E_T+\delta v\), using (Pt2) for the varying center and the uniform mean bound on \(Q_0^h\), the Laplace limit of
\(\delta^{-1}\langle U_{Tr}\psi_T,W_k U_{Tr}\psi_T\rangle\) against \(p e^{-pr}\) is
\[
\frac{Q_0(E)}{\pi}\|F\|_2^2\frac{p}{p+D(E)|q|^2}.
\]
For the fixed filter leave the energy integral unscaled. The same replacement error is $O(T^{-1/2})$, and dominated convergence in $L^1(\mathbb P)$ uses $\mathbb E Q_0^h(e)\le\pi/(2\lambda)$. The Laplace limit becomes
\[
 \int |F(e)|^2\frac{p}{p+D(e)|q|^2}\,\nu_\omega(de),
\]
since $\nu_\omega(de)=Q_0(e)\,de/\pi$ there almost surely. This is the only step at which the two limiting laws differ.

The unintegrated normalized functions have uniformly bounded \(L^1(\mathbb P)\) norm by mass conservation. As in D \S 6 the commutator with \(U_t\) applied to \(U_s\psi_T\) has mean square independent of \(s\), by cyclicity. Its mean-square norm is bounded by \(C |k|^2(1+\delta|t|)\) by (Pt10) at zero and at \(t\). Cauchy--Schwarz with the initial mass gives an \(L^1\) modulus at a time increment \(\Delta r\) of at most
\(C_{\lambda,F,q}(\sqrt{|\Delta r|}+(T\delta)^{-1/2})\).
Approximate a normalized interval indicator about \(1\) by linear combinations of the Laplace weights in \(L^1(dr)\) as in D \S 6, then shrink the interval. This proves convergence for a Fourier mode. Fourier inversion followed by the bound \(C(1+1/(T\delta))/R^2\) from (Pt10) on expected normalized mass outside a scaled radius \(R\) gives both (Pt8) and (Pt9). A different limit at \(\delta_T=1/T\) is given in the resolution-scale calculation.

\subsubsection{Coordinate second moment}

For the shrinking filter with the same \(E_T,\delta=\delta_T,F\) and each coordinate \(j\), the disorder average \textbf{before} any sample normalization satisfies
\begin{equation}
\lim_{T\to\infty}\frac{\mathbb E\|X_j U_T\psi_T\|^2}{T\delta}
 =2\sigma(E)\|F\|_2^2 .
\tag{Pt11}
\end{equation}
The test \(x_j^2\) is unbounded, so we compute this moment separately. Put \(g_T=|F_T|^2\), \(\omega=a-b\) and \(K_T(\omega)=(1-\cos(T\omega))/(T\omega^2)\), with \(K_T(0)=T/2\). By the displacement identity in R \S 8 and symmetry of the joint current measure,
\[
\begin{gathered}
\frac{\mathbb E\|[X_j,U_T]\psi_T\|^2}{2T\delta}\\
=\frac1\delta\int K_T(a-b)\frac{g_T(a)+g_T(b)}2\,d\Phi(a,b).
\end{gathered}
\]
This identity uses \(F_T(H)^*\) on the left of the squared displacement, hence also holds for complex \(F\).

Replace the endpoint mean by the segment mean \(\int_0^1 g_T(b+u(a-b))\,du\). Fix \(L>1\) and take \(T\) large enough that \(L/T<\delta\). On \(|\omega|\le L/T\) the pointwise difference is \(O_F(L/(T\delta))\) and vanishes unless \(b\) is in an enlarged filter window. The strip bound used in (Pt10) gives mass \(O_{\lambda,F}(\delta L/T)\). Thus the error on this strip is \(O_{\lambda,F}(L^2/(T\delta))\). For the endpoint mean on \(L/T<|\omega|<\delta\), each dyadic shell of radius \(r\) costs \(O_{\lambda,F}(1/(Tr))\) by the same strip bound and \(K_T\le2/(Tr^2)\) for \(|\omega|\ge r\). The sum is \(O_{\lambda,F}(1/L)\). The region \(|\omega|\ge\delta\) costs \(O_{\lambda,F}(1/(T\delta))\) by the Poisson product bound in (Pt10).

For the segment mean the whole expression equals
\[
\frac1\delta\int g_T(e)\int\frac{K_T(\omega)}{\pi}\,
                  \Sigma_e^0(d\omega)\,de
\]
by (Th1) and Pt5. Its tail above \(L/T\) costs \(O_{\lambda,F}(1/L)\) by dyadic summation of \(\Sigma_e^0([-r,r])\le C_\lambda r\) uniformly near \(E\), using the total mass bound at large \(r\). By the locally uniform symmetric derivative in Pt5 and evenness, \(T\Sigma^0_{e_T}(\,\cdot\,/T)\) converges vaguely to \(\sigma(E)\,dx\) for every \(e_T\to E\). The kernel \((1-\cos x)/(\pi x^2)\) has integral one. Taking \(T\to\infty\) at fixed \(L\) and then \(L\to\infty\), with \(e=E_T+\delta v\), gives \(\sigma(E)\|F\|_2^2\) in the displacement normalization above. Finally \(\mathbb E\|X_j\psi_T\|^2=O_{\lambda,F}(1)\) by (Pt10) at zero. Cauchy--Schwarz makes its cross term with the displacement \(o(T\delta)\), proving (Pt11).

\section{Reading the conductivity from the ground state}
At bandwidth $1/T$ the replacement error no longer vanishes. Appendix~A gives the two-energy law at this resolution and proves convergence of its coordinate second moments. Both statements matter: weak convergence alone could miss a small fast tail. Here we use them to recover the dc coefficient from an equal-time measurement.

\subsection{Zp4. Exact equal-time coefficients without a hypothesis on high moments}

Use \(P=1_{(-\infty,E)}(H)\), a coordinate \(j\), \(r(x)=|x|_\infty\), and write
\[
\begin{gathered}
J(R)=\mathbb E\sum_{r(x)\le R}x_j^2|P_{x0}|^2,\\
S_j(k)=\mathbb E\sum_x(1-\cos(kx_j))|P_{x0}|^2 .
\end{gathered}
\]
For each \(E\in I_\lambda\) one has
\begin{equation}
\begin{gathered}
\lim_{R\to\infty}\frac{J(R)}{\log R}=\frac{4\sigma(E)}{\pi},\\
\lim_{k\to0}\frac{S_j(k)}{k^2\log(1/|k|)}=\frac{2\sigma(E)}{\pi}.
\end{gathered}
\tag{Zp4}
\end{equation}
Here \(S_j\) is the connected static structure factor with the connected part taken before disorder averaging, as in D7. This removes the premise \(z_*=2\) from the previous way of obtaining exact coefficients on this interval. The proof uses the full spatial limit at the scale of a narrowing energy band. An upper bound on its second moment alone would not control a small amount of fast mass.

For real \(f\in C_c^\infty(\mathbb R)\) set \(f_h=f((H-E)/h)\). By (Zp2)--(Zp3) at \(\tau=0\), the scaled positive spatial measures for \(f_h\), of masses \(h^{-1}\mathbb E |(f_h)_{x0}|^2\) at \(\sqrt h\,x\), converge weakly and in each coordinate second moment. Hence their squared radii are uniformly integrable as \(h\downarrow0\), by bounded continuous truncation and convergence of the total second moment. In particular for any \(k=k_h\ne0\) with \(|k|/\sqrt h\to0\),
\begin{equation}
\sum_x \mathbb E |(f_h)_{x0}|^2
 \left|\frac{e^{ikx_j}-1}{k}-ix_j\right|^2\longrightarrow0.
\tag{Zp5}
\end{equation}
Indeed on compact scaled radii the scaled error tends uniformly to zero and its square is bounded by four times the scaled radius squared. The same holds for a second real \(g\).

Let \(\alpha_k\) be conjugation by \(\exp(ikX_j)\), and \(\tau_0\) the trace per site. Define the positive finite two-energy measure
\[
\mathcal M_k(U\times V)=\tau_0(1_U(H)\alpha_k(1_V(H))).
\]
This is the joint measure of left multiplication by \(H\) and right multiplication by \(\alpha_k(H)\) at the identity. Reflection of the lattice and trace cyclicity make it symmetric. Its marginals are the density-of-states measure. In particular \(\mathcal M_k\{a<E<b\}=S_j(k)\) by the projection identity and the evenness of the column weights.

Choose nonnegative smooth \(f,g\) supported strictly on the negative and positive half-lines respectively. The trace pairing of \((\alpha_k f_h-f_h)/k\) and \((\alpha_k g_h-g_h)/k\) equals \(-2\tau_0(f_h\alpha_k g_h)/k^2\), since \(f_hg_h=0\). By (Zp5) the same pairing is, up to \(o(1)\), that of the coordinate derivatives, since their norms stay bounded by (Zp3). Polarize the area formula in (Zp3), or the joint divided differences in (Pt7). The derivative pairing tends to
\(-2 b(E)\pi^{-2}\int f(a)g(b)(a-b)^{-2}\,da\,db\).
We have proved the following limit for every sequence \(h\downarrow0,\ k^2/h\to0,\ k\ne0\),
\begin{equation}
\begin{gathered}
\frac1{k^2}\int f((a-E)/h)g((b-E)/h)\,d\mathcal M_k\\
\longrightarrow\
 \frac{\sigma(E)}{\pi}\int\frac{f(x)g(y)}{(x-y)^2}\,dx\,dy.
\end{gathered}
\tag{Zp6}
\end{equation}

Now fix \(\delta>0\). In the region \(x<0<y,\ 1<y-x<2\) the integral of \((x-y)^{-2}\) is \(\int_1^2 dr/r=\log 2\). Approximate it from below within \(\delta\) by a finite sum of nonnegative smooth product functions bounded in sum by the indicator of this region. For example take closed mesh rectangles strictly inside, shrink their interiors slightly and use one-dimensional cutoffs. The boundary is area null and the integrand bounded there. By (Zp6) there are constants \(h_0>0,\ \eta>0\) such that if \(0<h<h_0,\ 0<k^2/h<\eta\), then
\[
\fitmath{0}{\mathcal M_k\{a<E<b,\ h<b-a<2h\}
 \ge k^2\frac{\sigma(E)}{\pi}(\log 2-2\delta).}
\]
Failure of this uniform statement for every pair of bounds would give a contradicting sequence in (Zp6). Sum over dyadic \(h\) between \(k^2/\eta\) and \(h_0\). The regions are disjoint and their count is \(2\log(1/|k|)/\log2+O_{\delta,E,\lambda}(1)\). Sending \(\delta\downarrow0\) yields the lower limit \(2\sigma(E)/\pi\) for the normalized structure factor.
By DC3--DC5 of Supplement Sec.~SP5, (Pt1) and bounded $B$, $\limsup J(R)/\log R\le4\sigma(E)/\pi$. Cubic symmetry bounds the tail outside $D_R=\{x:r(x)\le R\}$ by $O(R^{-2}\log R)$: on each dyadic annulus sum the three coordinate bounds and divide by the squared inner radius. Therefore
\[
 2S_j(k)/k^2\le J(R)+O\big(\log R/(kR)^2\big).
\]
Choose $|k|=(\log R)/R$. The remainder is $o(\log R)$ and $\log(1/|k|)\sim\log R$. The lower bound just proved for $S_j$ forces the matching lower bound for $J$. Conversely the upper bound for $J$ gives the matching upper bound for $S_j$ along this same relation, which parametrizes every sufficiently small positive $|k|$. This proves (Zp4).

\section{Discussion}
The two observables probe the same current coefficient in different limits. A shrinking energy filter measures $D(E)$ from the width of a normalized packet. Multiplying by the density of states gives the conductivity that also governs the logarithmic growth of the Fermi-projection moment. These identities hold inside the open moving window; at the unresolved boundary the comparison of the two spectral sets and the critical transport exponent remain open.

A fixed energy filter can collect contributions from many transport energies. For the box law let a smooth compactly supported filter $0\le f\le1$ equal one near a nonempty compact set $K$ of spectral energies outside the region of strong dynamical localization. Write $s=\dim_{\rm H} K$ and let $z_0>2$ be the infimum on $K$ of the finite-cube exponent in Supplement SP1, D5. For $p>0$ the disorder-averaged Abel moment of D4 satisfies
\begin{equation}
 \liminf_{T\to\infty}\frac{\log M_p(f,T)}{p\log T}
 \ge \max\left\{0,\frac{p-5+z_0+2s}{3p}\right\}.
 \tag{Zp7}
\end{equation}
The gain comes from disjoint energy intervals whose resolvent heights may differ (SP1, D10). For packets prepared with a shrinking filter, SP27 instead treats position and displacement directly at prescribed times.

\begin{figure*}[t]
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\label{fig:shell}Fixed-window normalization of Ref.~\cite{WenOverview}. (a),(b) Leading rescaled conductivity and free density of states, evaluated on a $140^3$ midpoint grid with energy bins of width $0.05$. Outside $J$ the curves illustrate the free-shell functions. Vertical guides mark the free saddle energy $-2$. (c) Normalized longitudinal absorption $w^2/(w^2+D_*^2\xi^4)$ in the joint limit at wave number $\lambda\xi/\sqrt{t}$ and frequency $w/t$, with the limiting rescaled diffusivity set to $D_*=1$ for illustration. The positive-frequency response at nonzero wave number differs from the zero-wave-number plateau.}
\end{figure*}
\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25890109/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25890109}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}

\appendix
\section{Inverse-time resolution and the second moment}
\subsection{Zp1. A two-energy limit with a position phase}

Use the conclusions and hypotheses of Pt1--Pt6, including fixed positive disorder and \(E_h\to E\in I_\lambda\) as \(h\downarrow0\). Write \(A_h=(H-E_h)/h,\ k_h=\sqrt h\,q\) for fixed \(q\in\mathbb R^3\), \(W_k=\exp(ik\cdot X)\). For arbitrary \(f,g\in L^2(\mathbb R)\) define
\[
\begin{gathered}
\Pi_h(f,g)=\frac1h\mathbb E
 \langle f(A_h)\delta_0,W_{k_h}g(A_h)\delta_0\rangle ,\\
\widehat f(t)=(2\pi)^{-1/2}\int e^{itx} f(x)\,dx.
\end{gathered}
\]
Use the unitary extension for \(L^2\). The following limit is for the disorder mean,
\begin{equation}
\lim_{h\downarrow0}\Pi_h(f,g)
 =n(E)\int_{\mathbb R}\overline{\widehat f(t)}\,\widehat g(t)
               e^{-D(E)|q|^2|t|}\,dt .
\tag{Zp1}
\end{equation}
The normalization is meaningful for equivalence classes by spectral averaging. Cauchy--Schwarz and the bounded mean density give \(|\Pi_h(f,g)|\le (2\lambda)^{-1}\|f\|_2\|g\|_2\). We prove convergence on spans of the functions \(r_z(x)=(x-z)^{-1}\), \(\Im z\ne0\). These spans are dense since the differences \(r_{a+ib}-r_{a-ib}\) give all translates of a Poisson kernel, and a function orthogonal to all such kernels is zero by approximation to the identity.

For \(\Im z=y>0\) the diagonal \(\Pi_h(r_z,r_z)\) converges by (Pt2) at center \(E_h+h\Re z\), height \(hy\), to
\[
\frac{m(E)}{y+D(E)|q|^2/2}.
\]
This agrees with (Zp1) because \(\widehat r_z(t)=i\sqrt{2\pi}1_{t>0}e^{itz}\) in the upper half-plane. Real symmetry of \(H\) gives the same diagonal with \(|y|\) in the lower half-plane, with time support now negative. On each product of matching half-planes the mixed pairing is antiholomorphic in the first argument and holomorphic in the second. It is locally bounded uniformly in \(h\) by the \(L^2\) bound. For every subsequential holomorphic limit in \((\bar z,w)\), the diagonal determines the entire function, by the power series argument of R \S 7.1. This proves the limit there. It does not yet identify pairs with opposite imaginary signs.

\subsection{Zp2. The two resolvents in the same half-plane}

For the remaining pairing \(\Pi_h(r_{\bar z},r_w)\) both resolvents in the matrix element after taking the adjoint are in the upper half-plane. We prove its limit is zero. First consider \(z=ia,\ w=ib\) with \(0<a<b<2a\). Let \(\zeta=E_h+iah,\ \xi=E_h+ibh\), and use \(G_\zeta=(H-\zeta)^{-1}\) and \(G_\xi\) likewise. At zero wave number the expression equals
\[
\frac{h}{\zeta-\xi}\,\mathbb E[(G_\zeta-G_\xi)_{00}].
\]
To see directly that it tends to zero, its spectral integral after rescaling is
\(\int r_{ia}(x)r_{ib}(x)n(E_h+hx)\,dx\).
Use the bounded density globally and its continuity near \(E\). The integrable product has integral zero by closing the contour below. This argument needs no integrability of the limiting real part of a single resolvent.

Suppose \(q\ne0\). Use Ht4 and R \S \S 3--4 at \(u=ah,\ \alpha=b/a\). On their torus round \(k_h\) to the nearest reciprocal grid vector \(k\). Use the two real probes
\[
f_1(x)=\cos(k\cdot x)/|k|,\qquad
 f_2(x)=\sin(k\cdot x)/|k|.
\]
The power-small estimate for the \textbf{second finite readout} of R (4) holds with these probes. To justify the change, their Lipschitz constants are at most one, so R \S \S 2.2--2.4's row estimate and passive cost (7) are unchanged. The initial bound \(sD_0(f_j)\le C_\lambda N\) follows from the nearest-neighbor comparison and \(\Lambda(f_j)\le C N\). The propagation on the subspace (12) uses the sup norm only in the scalar square bound \(Ct\|f_j\|_\infty^4/N\), now \(O_q(t h^{-2}/N)\), smaller than with the original probe. The same change applies to the scalar bound in R \S 4.2. In (21) the trial on all ports remains \(O_\lambda(N/t)\) in unscaled units. The matrix and column estimates there use only (21) and the two valid histories. Thus the normalized Schur evaluation (22) is still power-small in expectation. We use the endpoint equality in R \S 4.3 before any approximation by a velocity. The small-slope approximation in R \S 1 would be invalid for this wave number.

Summing the two squared differences and using torus translation invariance gives
\[
\begin{gathered}
\frac{2(\zeta-\xi)^2}{|k|^2}\,
 \mathbb E\sum_x (1-\cos(k\cdot x))
     G_\zeta^{\rm tor}(0,x)G_\xi^{\rm tor}(x,0)\\
=o(1).
\end{gathered}
\]
The prefactor divided by \(h\) tends to \(-2(a-b)^2/|q|^2\ne0\). Coupling to the infinite sample, truncation beyond \(h^{-2}\), and changing the wave number by \(O(1/L)\) give \(o(1)\) after multiplication by \(h\). Indeed the discarded terms have exponential tails as in R \S 1. In the retained ball the phase change is \(O(h^{-2}/L)\), and \(h\) times the expected sum of absolute products is bounded by Cauchy--Schwarz, Ward and one-site averaging. The sine part vanishes by reflection. Combining with the zero wave number proves the desired zero limit for all such \(a,b\).

The pairing in \((z,w)\) is now holomorphic in both variables on the product of upper half-planes and locally uniformly bounded. For any subsequential limit fix \(z=ia\) and vary \(b\) in the stated open interval. Uniqueness in \(w\), then in \(z\), gives zero identically. Conjugation and reversing the wave number give the other case. With the density argument in Zp1 this proves (Zp1) for all the stated tests.

\subsection{Zp3. At a real time and a specified energy}

Let \(T=1/h\), \(\tau\in\mathbb R\) fixed, and take the initial packet \(F(A_h)\delta_0\) for any nonzero \(F\in L^2(\mathbb R)\). Evolve it to time \(\tau T\). For every bounded continuous test \(\phi\),
\begin{equation}
\begin{gathered}
T\,\mathbb E\sum_x\phi(x/\sqrt T)
      |(e^{-i\tau T H}F(A_{1/T}))_{x0}|^2\\
\hspace{5mm}\longrightarrow
 n(E)\int_{\mathbb R}|\widehat F(t-\tau)|^2\\
     {}\times\left(\int\phi\,d\mathcal N(0,2D(E)|t|I_3)\right)dt .
\end{gathered}
\tag{Zp2}
\end{equation}
In fact the irrelevant scalar phase cancels, and the test in (Zp1) is \(f(x)=e^{-i\tau x}F(x)\) on both sides. The limit at zero wave number is \(n(E)\|F\|_2^2\). Normalize the positive finite measures by their total mass and apply the continuity theorem for characteristic functions. The limit is continuous at zero by dominated convergence, proving (Zp2). The mass of the zero-time Gaussian is interpreted as a point mass. At this resolution the initial filter acts on the same time scale as the experiment. Its time distribution survives even in the disorder mean. The result differs from the single Gaussian of (Pt9).

For a smooth compactly supported \(F\), the coordinate second moment also converges to that of (Zp2). Indeed with \(f(x)=e^{-i\tau x}F(x)\), the normalized coordinate moment is
\begin{equation}
\begin{gathered}
\fitmath{29}{\mathbb E\sum_x x_j^2 |f(A_h)_{x0}|^2
 =\int\left|\frac{f(a)-f(b)}{a-b}\right|^2\,d\mu_h(a,b)}\\
\longrightarrow\ 2\sigma(E)\int |t|\,|\widehat f(t)|^2dt .
\end{gathered}
\tag{Zp3}
\end{equation}
Here \(\mu_h\) is the scaled current measure in (Pt7). The commutator formula follows from DC3 with complex conjugation in the squared norm. Divide the squared quotient by \(p_i(a)p_i(b)\). It extends continuously to the product compactification, using \(|f'|^2\) on the diagonal, \((1+a^2)|f(a)|^2\) as \(|b|\to\infty\) with \(a\) fixed, and zero when both escape. Thus the weighted convergence in Pt5 applies directly. The area integral of the squared quotient equals \(2\pi\int |t||\widehat f(t)|^2dt\) by Plancherel in the common translation and \(\int 2(1-\cos tr)r^{-2}dr=2\pi|t|\). Multiplication by \(b(E)/\pi^2\) proves (Zp3). The coefficient agrees with \(2n(E)D(E)\) as required.

\section{Fixed-window normalization and the weak-disorder limit}
On $J=-6+(5e_2/8,7e_2/8)$, with $e_2$ from Ref.~\cite{OAI26}, the fixed-window comparison of Ref.~\cite{WenOverview} and Supplement, Sec.~SP2, give, uniformly on $J$,
\[
 \lim_{\lambda\downarrow0}\lambda^2\sigma(E)
 =\frac{3}{2\pi}\langle (2\sin q_1)^2\rangle_{a(q)=E},
\]
where $a(q)=-2\sum_j\cos q_j$ and brackets denote the normalized coarea average. Figure~\ref{fig:shell} compares this coefficient with the corresponding free density of states. Here disorder is taken to zero after the dc limit. This normalization is distinct from the joint scaling limit in Supplement, Sec.~SP8.

\end{document}